\documentclass[11pt,reqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,mathtools,microtype,enumitem}
\usepackage[letterpaper,margin=1in]{geometry}
\usepackage{xcolor,eso-pic}
\definecolor{slatenavy}{HTML}{4A607A}
\AddToShipoutPictureBG{\AtPageLowerLeft{\put(\LenToUnit{\dimexpr\paperwidth-13.3mm\relax},\LenToUnit{11mm}){\color{slatenavy}\rule{1.3mm}{1.3mm}}\put(\LenToUnit{\dimexpr\paperwidth-13.3mm\relax},\LenToUnit{\dimexpr\paperheight-12.3mm\relax}){\color{slatenavy}\rule{1.3mm}{1.3mm}}}}
\usepackage[colorlinks=true,urlcolor=blue,linkcolor=black,citecolor=black,hypertexnames=false]{hyperref}
\hypersetup{
  pdftitle={Light Doping Splits the Hubbard Model into Two Phases at Small Positive Temperature at Every Fixed Strong Repulsion U},
  pdfauthor={Dave Goel}
}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\numberwithin{equation}{section}
\newcommand{\Z}{\mathbb{Z}}
\newcommand{\E}{\mathbf{E}}

\newcommand{\cE}{\mathcal{E}}
\newcommand{\cG}{\mathcal{G}}
\newcommand{\cN}{\mathcal{N}}

\newcommand{\sD}{\mathsf{d}}

\newcommand{\sH}{\mathsf{H}}

\newcommand{\sM}{\mathfrak{M}}

\newcommand{\cK}{\mathcal K}

\newcommand{\vk}{\varkappa}
\newcommand{\DD}{\mathfrak D}
\DeclareMathOperator{\Pay}{Pay}

\DeclareMathOperator{\Tr}{Tr}

\newcommand{\one}{\mathbf{1}}

\newcommand{\abs}[1]{\lvert #1\rvert}

\DeclareMathOperator{\supp}{supp}

\newcommand{\cL}{\mathcal{L}}
\newcommand{\cO}{\mathcal{O}}

\newcommand{\cQ}{\mathcal{Q}}

\newcommand{\sF}{\mathsf{F}}
\newcommand{\sL}{\mathsf{L}}

\newcommand{\ket}[1]{\lvert #1\rangle}

\newcommand{\cF}{\mathcal{F}}
\title[Phase separation in the Hubbard model at small positive temperature]{Light Doping Splits the Hubbard Model into Two Phases at Small Positive Temperature at Every Fixed Strong Repulsion $U$}
\author{Dave Goel}

\begin{document}

\maketitle

\begin{center}
\vspace{-1.2\baselineskip}
\footnotesize $\vphantom{1}$\href{https://doi.org/10.5281/zenodo.25603589}{December 24, 2026, 14:45 UTC}\footnotemark[1] \textperiodcentered{} \href{https://mathpreprints.org/XVJFQ.HJSBS}{mathpreprints.org/XVJFQ.HJSBS}
\end{center}
\vspace{0.5\baselineskip}

\begin{abstract}
We consider the Hubbard model with hopping between nearest neighbors on the square and on the simple cubic lattice, close to half filling. In companion papers it was proved that at every fixed large repulsion $U$ the ground states separate into an undoped phase and a phase that is rich in holes. Here we prove that this separation persists at small positive temperature. For every fixed large $U$ and all temperatures $0<T\le T_U$, where $T_U$ is small depending on $U$ and is not estimated, the free energy per site is an affine function of the density of the holes on an interval that is as long as at temperature zero, up to a part that is as small as we like if $U$ is large. So the density jumps as a function of the chemical potential, a phase transition of first order. In two dimensions there is no magnetic order at positive temperature, by the form of the theorem of Mermin and Wagner for the Hubbard model, but the density jumps there too. The proof does not use a cluster expansion, because neither phase is known explicitly. It uses the variational principle. Two restricted free energies are defined, one for states that are rich in holes in most places and one for states with few holes in most places, and they are equal at one chemical potential. The free energy of a region of any shape is compared with these two numbers by a quantum version of Shearer's inequality, which follows from the strong subadditivity of the entropy. The result holds in the same form for the $t$-$J$ model with a small fixed exchange $J$.\footnotemark[2]
\end{abstract}
\footnotetext[1]{\raggedright Public chronology (UTC; \href{https://mathpreprints.org/XVJFQ.HJSBS}{mathpreprints.org/XVJFQ.HJSBS} and \href{https://github.com/david44hello/paper_hubbard-model-phase-separation-at-small-positive-temperature/tree/main/timestamps}{timestamp proofs}):
\begin{itemize}[leftmargin=1.05em,topsep=0.5pt,itemsep=0.2pt,parsep=0pt]\raggedright
\item \textbf{2026-12-24, 14:45 UTC} --- v1: \href{https://doi.org/10.5281/zenodo.25603589}{doi:10.5281/zenodo.25603589} (latest \href{https://doi.org/10.5281/zenodo.25603588}{25603588}) \textperiodcentered{} \href{https://github.com/david44hello/paper_hubbard-model-phase-separation-at-small-positive-temperature/tree/v1}{GitHub v1}
\item \textbf{2026-12-29, 22:25 UTC} --- v2: \href{https://doi.org/10.5281/zenodo.25770884}{doi:10.5281/zenodo.25770884} \textperiodcentered{} \href{https://github.com/david44hello/paper_hubbard-model-phase-separation-at-small-positive-temperature/tree/v2}{GitHub v2}
\end{itemize}}
\footnotetext[2]{\raggedright \mathchardef\UrlBigBreakPenalty=10000 \renewcommand{\UrlFont}{\ttfamily\fontsize{6.3}{7.8}\selectfont}Lean source link (when available):\\ \url{https://github.com/david44hello/paper_hubbard-model-phase-separation-at-small-positive-temperature/tree/main/lean}}
\setcounter{footnote}{2}

\section{Introduction and results}\label{sec:intro}
\subsection{The model and the results}
Let $d=2$ or $3$, let $\Lambda=(\Z/L\Z)^d$ with $L$ even, $N=L^d$, and
\begin{equation}\label{eq:hubbard}
 H=-\sum_{\langle x,y\rangle,\sigma}\big(c^\dagger_{x\sigma}c_{y\sigma}+c^\dagger_{y\sigma}c_{x\sigma}\big)+U\sum_xn_{x\uparrow}n_{x\downarrow} .
\end{equation}
For $0<T<\infty$ and a density $\delta\in[-1,1]$ let
\[
 \mathsf f_{U,T}(\delta)=-T\lim\frac1N\log\Tr_{N-h}e^{-H/T}\qquad(L\to\infty,\ h/N\to\delta),
\]
where the trace is over the states with $N-h$ electrons. $\mathsf f_{U,T}$ is the free energy per site and a convex function of the density $\delta$ of the holes. Let $J=4/U$, $R=J^{-1/(d+2)}$, and let $\rho_*>0$ be the number in \cite[(1.2)]{N}, which depends only on $d$. At the temperature zero, that is, for the lowest energy per site, it was proved in \cite{M,N} that for large $U$ the function is affine on an interval from $0$ to nearly $\rho_*R^{-d}$.
\begin{theorem}[Phase separation at positive temperature]\label{r:thm:main}
Let $d=2$ or $3$. For every $0<\nu<\frac12$ there is $U_\nu$, and for every fixed $U\ge U_\nu$ there is $T_U>0$, which depends also on $\nu$, such that for all $0<T\le T_U$ the function $\mathsf f_{U,T}$ is affine on the interval
\[
 \nu\,\rho_*R^{-d}\le\delta\le(1-\nu)\,\rho_*R^{-d} .
\]
\end{theorem}
\begin{corollary}[First-order transition]\label{r:cor:jump}
In the same situation there is a chemical potential at which the pressure, as a function of the chemical potential at the fixed temperature $T$, is not differentiable. The density of the holes jumps there from a value $\delta_-\le\nu\rho_*R^{-d}$ to a value $\delta_+\ge(1-\nu)\rho_*R^{-d}$. In the infinite system there are at least two equilibrium states at this chemical potential that are invariant under translations, with the densities $\delta_-$ and $\delta_+$.
\end{corollary}
\begin{proof}
The pressure and $\mathsf f_{U,T}$ are conjugate convex functions. So at the chemical potential $\mu_{\rm c}$ that is the slope of $\mathsf f_{U,T}$ on the interval in the theorem the two one-sided derivatives $\delta_-<\delta_+$ of the pressure lie on the two sides of this interval. We take equilibrium states that are invariant under translations, at chemical potentials below and above $\mu_{\rm c}$ that converge to $\mu_{\rm c}$ and at which the pressure is differentiable. Their densities are its derivatives. Limits of equilibrium states are equilibrium states \cite{ArakiMoriya}, so two limit points have the densities $\delta_-$ and $\delta_+$.
\end{proof}
\emph{Other models.} The theorem and its proof hold for all Hamiltonians of the class in \cite[Section 2.1]{M} with a small number $\varepsilon$, and for the $t$-$J$ model with a small fixed exchange $J$ in place of $4/U$. The $t$-$J$ model is the Hamiltonian \cite[(2.1)]{M} with $Z'=Z''=0$, restricted to the states without doubly occupied sites. All operations in the proof map such states to such states, all minima are taken over them, and Lemma~\ref{r:lem:few} is not needed. The inequality \eqref{r:eq:steep} follows from \cite[(3.6)]{M}, whose proof compares states without doubly occupied sites.
\subsection{What the results do not say}
\begin{enumerate}[label=(\alph*),leftmargin=2em]
\item We do not compute $U_\nu$ or $T_U$. In the proof $T$ has to be small depending on $U$, and we have no estimate of the critical temperature.
\item At positive temperature one expects a small density of holes also in the phase with few holes. We prove only that it is at most $\nu\rho_*R^{-d}$.
\item We say nothing about magnetic order. For $d=2$ there is none at positive temperature. The theorem of Mermin and Wagner \cite{MerminWagner} was proved for the Hubbard model in \cite{Ghosh}, see also \cite{KomaTasaki}. For $d=3$ one expects it in the phase with few holes. We do not classify the equilibrium states, and we do not exclude other kinds of order.
\item We do not prove that the holes lie in one region of the crystal, as at the temperature zero in \cite{O}.
\item The model has no Coulomb repulsion at large distances, and we say nothing about superconductivity.
\end{enumerate}
\subsection{Idea of the proof}
\emph{The problem.} At the temperature zero regions that are full of holes and regions with few holes are separated by contours, and every contour costs an energy. At positive temperature one expects small contours everywhere, and they can lower the free energy by an amount that is proportional to the volume. So the regions between the \emph{large} contours have to be compared with the exact pressure of the model. In the theory of Pirogov and Sinai \cite{PS} this is done with cluster expansions around explicit ground states. Here the ground states are not known.

\emph{Two restricted free energies.} We minimize the free energy with a small penalty for states in which more than a certain small part of the cubes is not full of holes, and in the same way for few holes. Both minima are concave functions of the chemical potential, and there is a point where they are equal. We show that at this point both are equal to the free energy without a penalty. So there are two equilibrium states with different densities.

\emph{Regions of any shape.} For this we need a lower bound for the free energy of a region between large contours, with an error that is proportional to its surface. We replace the outside of the region by the minimizer with the penalty. The energy is additive up to a small price for the surface, by the joining of states in \cite{J,K,M}. For the entropy of the minimizer outside of the region we use that the mean over all translations of a set $Y$ of the entropies $S(f_{Y+\tau})$ is at least $\frac{\abs Y}{\abs\Lambda}S(f)$. This is the inequality of Shearer. It needs only strong subadditivity, and holds for quantum systems and sets of any shape. \emph{It replaces the cluster expansion.}

\emph{The end.} The labels of the contours have an entropy, but large contours are so expensive that this entropy is small. Only the labels near large contours are read, as in \cite{M}, so the small contours elsewhere need not be known.

\subsection{Related work}
\emph{Phase separation.} The idea for doped antiferromagnets is due to Emery, Kivelson and Lin \cite{EKL}, see also \cite{Visscher}. The proofs at the temperature zero are in \cite{J,K,M,N}. At positive temperature we know of no earlier proof of a phase separation, that is, of a jump of the density, in the Hubbard or the $t$-$J$ model with the same hopping amplitude for all electrons, in two or three dimensions. For the Falicov--Kimball model, where one kind of particles does not move, Freericks, Lieb and Ueltschi \cite{FLU} proved segregation at the temperature zero, and at positive temperature upper and lower bounds for the free energy of the moving particles for each fixed configuration of the other ones, and bounds for the full free energy in terms of an Ising model. They expect a transition of first order and write that a rigorous treatment is beyond reach at present. Two arguments against a phase separation, \cite{Au} at low doping on bipartite lattices of any dimension and for $T\ge0$, and \cite{Su} on the square lattice at positive temperature, use assumptions that are not proved, on the analyticity or on the form of the density as a function of the chemical potential. The rigorous part of \cite{Su} concerns the chemical potential $\frac U2$, where the density is one. The jump in Theorem~\ref{r:thm:main} occurs at another value. Numerical studies in two dimensions with cluster methods find a transition of first order at positive temperature, for certain parameters \cite{MJM,Sordi}.

\emph{Magnetic order.} In the half-filled Hubbard model at strong repulsion, N\'eel order at positive temperature is treated in the preprint \cite{Neel}, and for $d\ge4$ in the preprint \cite{MS}. This concerns the density one.

\emph{Methods.} The theory of phase transitions of first order without a symmetry is due to Pirogov and Sinai \cite{PS}, see also \cite{Zahradnik}. For quantum models that are small perturbations of classical ones it was developed in \cite{BKU,DFF}. All these works use convergent expansions for contours, or equivalent equations. Shearer's inequality for quantum entropies is \cite[Theorem 3.1]{CarlenLieb} for tensor products, see also \cite{BSW}. We give the short proof from the strong subadditivity, which holds in the same way for fermions. For the hard-core model on regular bipartite graphs Shearer's inequality was used in \cite{Kahn} to bound a partition function without an expansion. For classical lattice systems whose phases are related by a symmetry it was used in proofs of long-range order \cite{PeledSpinka}. We do not know of an earlier use for two phases that are not related by a symmetry.

\section{Setting}\label{r:sec:setting}
We use the class of Hamiltonians and the notation of \cite[Sections 2 and 3]{M}: the transformed Hamiltonian $\sH$ with the small number $\varepsilon$, lengths in units of $R$, energies in units of $R^{-2}$, $V=\abs\Lambda$, and the energies $\cE^\mu_Y$ and $\cE^{\mu,\vk}_Y$ of \cite[(3.2)]{M}. A \emph{state} is a density matrix on the Fock space of the torus $\Lambda$ that commutes with the total charge. The class for $\varepsilon$ contains the one for a smaller number, so we may assume $\varepsilon\ge R^{-10}$. Let $T>0$ be the temperature, $\mathsf t=R^2T$, $S(f)=-\Tr f\log f$ the entropy, and
\[
 \cF^\mu(f)=\cE^\mu_\Lambda(f)-\mathsf t\,S(f),\qquad-\mathsf P_L(\mu)=V^{-1}\min_f\cF^\mu(f) .
\]
The unitary transformation of \cite[Lemma 2.1]{M} changes neither the entropy nor the charge, and the operator that is left out there has a norm that goes to zero as $L\to\infty$. So $\mathsf P_L$ is, up to units and $o(1)$, the pressure of the original model. As $L\to\infty$ it converges to a convex function $\mathsf P(\mu)$, uniformly on bounded intervals, and
\begin{equation}\label{r:eq:legendre}
 \mathsf f(\rho)=\sup_\mu\big(\mu\rho-\mathsf P(\mu)\big)
\end{equation}
is the free energy per volume at the charge density $\rho$. \emph{Only the chemical potentials $\mu$ with $\abs{\mu-\kappa_d}\le\eta_1$ are important, with a small number $\eta_1$.}

\emph{The order of the numbers.} If Theorem~\ref{r:thm:main} holds for a number $\nu$, it holds for all larger ones. So we may assume that $\nu$, and with it $b=\nu/100$, is as small as we need, depending only on $d$. We choose $\nu$, $b$, $w$, $\eta$, $M$, $c_4$, $c_5$, $s_1$, $\delta$, $n_0$, $\tau_0$ as in \cite[Section 8]{M}, with $8b$ in place of the number $\nu$ there, then $\eta_1$, then $\varepsilon_*$ and $R$, \emph{and at last $T$.} So $R$ is fixed before $T$, and a product $\mathsf t\,C_R$ with a constant $C_R$ that depends on $R$ and on all other numbers is as small as we like. Only the number $k$ of the levels and $L$ come after $T$. (As in \cite{J,M} $L$ is a multiple of certain numbers, among them $\ell_kR$. Since the limits exist, it is enough to consider one sequence of such $L$.) $C,c>0$ depend only on $d$, and $c_b,C_b>0$ on $d$ and $b$. $\zeta$ denotes numbers that are as small as we like if $\varepsilon$ is small and $R$ is large, also compared with $\eta_1$. Let
\[
 \kappa''=s_1^{-2} .
\]

\subsection{Three facts about the entropy}
For a set $Y$ of sites $f_Y$ is the restriction of the state $f$. All our states commute with the charge, so they are even, and the restrictions of a state to disjoint sets have the usual properties although the particles are fermions \cite{ArakiMoriya,Moriya}: \emph{strong subadditivity} and the triangle inequality,
\begin{equation}\label{r:eq:ssa}
 S(f_{Y\cup Y'})+S(f_{Y\cap Y'})\le S(f_Y)+S(f_{Y'}),\qquad S(f_{Y\cup Y'})\ge S(f_Y)-S(f_{Y'})\ \text{ for }Y\cap Y'=\emptyset .
\end{equation}
\begin{lemma}[Covers]\label{r:lem:shearer}
Let $Y_1,\dots,Y_n$ be sets of sites such that every site of $\Lambda$ belongs to at least $m$ of them. Then $\sum_iS(f_{Y_i})\ge m\,S(f)$ for every state $f$. In particular the mean over all translations $\tau$ of the torus satisfies
\[
 \E_\tau S(f_{Y+\tau})\ge\frac{\abs Y}V\,S(f)\qquad\text{for every set $Y$ of sites.}
\]
\end{lemma}
\emph{For classical entropies this is Shearer's inequality. No property of the state or of the form of $Y$ is used.}
\begin{proof}
If neither $Y_i\subset Y_j$ nor $Y_j\subset Y_i$, we replace this pair by $Y_i\cup Y_j$ and $Y_i\cap Y_j$. By \eqref{r:eq:ssa} the sum does not increase, and every site belongs to as many sets as before. The sum of the squares of the numbers of the sites in the sets increases, so after finitely many steps the sets are ordered by inclusion. Every site belongs to at least $m$ of them, so it belongs to the $m$ largest ones. So these are equal to $\Lambda$, and the other ones have a nonnegative entropy. For the second claim we take all sets $Y+\tau$. Every site belongs to as many of them as $Y$ has sites.
\end{proof}
\begin{lemma}[Local operations]\label{r:lem:local}
Let $Z$ be a set of sites with $\abs Z$ in units of $R$, and let $\mathcal T$ be an operation on states (a completely positive map that preserves the trace and the parity) that acts only on the sites in $Z$. Then $S(\mathcal T(f))\ge S(f)-2\log4\cdot R^d\abs Z$.
\end{lemma}
\begin{proof}
By \eqref{r:eq:ssa} $S(\mathcal T(f))\ge S(\mathcal T(f)_{Z^c})-S(\mathcal T(f)_Z)$, $\mathcal T(f)_{Z^c}=f_{Z^c}$ and $S(f_{Z^c})\ge S(f)-S(f_Z)$. The entropy of a state on $n$ sites is at most $n\log4$.
\end{proof}
The third fact is subadditivity, $S(f)\le\sum_iS(f_{Y_i})$ for a partition of $\Lambda$ into the sets $Y_i$, which is contained in \eqref{r:eq:ssa}.

\subsection{What is used at temperature zero}
Let $Q+x$ be the translates of one cube of the side $s_1$ by all vectors $x$ of the lattice, and $u_{Q+x}$ the scaled charges with the translates of $\chi_Q$. Let $\E_x$ be the mean over $x$. With the functions $\alpha^f_1$, $\alpha_1^e$ of \cite[Section 4.1]{M} for the first level let
\[
 \mathsf w_f=\cos^2\alpha_1^f,\quad\mathsf w_e=\sin^2\alpha_1^f\cos^2\alpha_1^e,\quad\mathsf w_n=\sin^2\alpha_1^f\sin^2\alpha_1^e,\qquad\mathsf w_f+\mathsf w_e+\mathsf w_n=1,
\]
as functions of $u$. $\mathsf w_f=0$ unless $1-b\le u\le2+b$, and $\mathsf w_e=0$ unless $\abs u\le\frac b3$. For a state $f$ let
\begin{gather*}
 \mathsf a_f=\E_x\langle\mathsf w_f(u_{Q+x})\rangle,\qquad\mathsf a_e=\E_x\langle\mathsf w_e(u_{Q+x})\rangle,\\
 \mathsf a_n=\E_x\langle\mathsf w_n(u_{Q+x})(1+\abs{u_{Q+x}})\rangle,\qquad\mathsf o=\E_x\langle(u_{Q+x}-1-b)_+\rangle .
\end{gather*}
So $\mathsf a_f$ and $\mathsf a_e$ are the parts of the volume with full and with low cubes, and $\mathsf a_f+\mathsf a_e+\mathsf a_n\ge1$. The mean of $u_{Q+x}$ over $x$ is $q_\Lambda/(\rho_*V)$, and so
\begin{equation}\label{r:eq:qbounds}
 (1-b)\mathsf a_f-\tfrac b3\mathsf a_e-\mathsf a_n\le\frac{\langle q_\Lambda\rangle_f}{\rho_*V}\le(1+b)\mathsf a_f+\tfrac b3\mathsf a_e+\mathsf a_n+\mathsf o .
\end{equation}
\begin{lemma}\label{r:lem:zero}
For every $\zeta>0$, small $\varepsilon$, large $R$ and $L\ge L_0$ we have for all states $f$, with $\kappa=\kappa_d$,
\[
 \frac{\cE^\kappa_\Lambda(f)}V\ge-\zeta,\qquad\frac{\cE^\kappa_\Lambda(f)}V\ge\frac{c_b}{s_1}\,\mathsf a_n-3a_1-\zeta,\qquad\frac{\cE^\kappa_\Lambda(f)}V\ge c_b\,\mathsf o-Cs_1^{-1/2}-\zeta .
\]
Here $a_1$ is the number in \cite[Proposition 5.3]{M}, which is smaller than every fixed power of $s_1^{-1}$ for large $s_1$. There are states $\Phi_e$, $\Phi_f$ with $\cE_\Lambda^\kappa\le\zeta V$ and the charges $0$ and at least $(1-b)\rho_*V$, such that $1-\mathsf a_e\le b$ for the first one and $1-\mathsf a_f\le2b$ for the second one.
\end{lemma}
\begin{proof}
\emph{The first claim.} Let $E(\rho)$ be the lowest energy per volume in \cite[Section 3.3]{M}. By \cite[(3.3)]{M} there is $C_1$ such that $\cE_\Lambda^\kappa(f)\ge V$ if the charge density is not in $[-C_1,C_1]$. For $0\le\rho\le\rho_*$ we have $\abs{E(\rho)-\kappa\rho}\le\zeta$ by \cite[(3.5)]{M}, and $E(0)=0$. Since $E$ is convex, it lies outside of $[0,\rho_*]$ above the line through its points at $0$ and $\rho_*$. So $E(\rho)-\kappa\rho\ge-C\zeta$ for $\abs\rho\le C_1$.

\emph{The second claim} is \cite[Proposition 9.1]{M} for the grid of the cubes with $k=1$ and for each of its translations. We use that the numbers $p$ and $m-\kappa$ there are as small as we like, and \cite[(3.3)]{M} for the charge, if $\cE_\Lambda^\kappa(f)\le V$. If the energy is $eV$ with $e>1$, we mix $f$ with a state with the charge zero and the energy $o(1)V$ such that the energy of the mixture is $V$. Then \cite[(3.3)]{M} shows that $f$ has at most $C(1+e)V$ defects. So $\mathsf a_n$ and $\mathsf o$ are at most $C(1+e)$, and the second and the third claim are trivial for small $c_b$.

\emph{The third claim.} So we may assume $\cE_\Lambda^\kappa(f)\le V$. Then the density of the defects is at most $C$ by \cite[(3.3)]{M}. We cut the torus into cubes $K$ of a side between $\frac12s_1^{1/2}$ and $s_1^{1/2}$, in the mean over the translations of this partition. As in the proof of \cite[(2.3)]{O} the energy of $f$ is at least the sum of the energies in the cubes, up to $Cs_1^{-1/2}V$, and the energy in $K$ is at least $\abs K$ times the mean of $E(n_K/\abs K)-\kappa n_K/\abs K$, up to $Cs_1^{-1/2}\abs K$ in the mean, where $n_K$ is the charge in $K$. By \cite[(2.4)]{O}
\begin{equation}\label{r:eq:steep}
 E(\rho)-\kappa\rho\ge c_b\big(\rho-(1+\tfrac b2)\rho_*\big)_+-\zeta .
\end{equation}
(This is shown there for the Hubbard model. For the other Hamiltonians of the class it follows from the comparison \cite[(3.6)]{M}, which holds with the same proof for $0\le\rho\le2\rho_*$, and from the convexity.) The function $\chi_Q^2$ varies on a cube $K$ by at most $Cs_1^{-1/2}$. So $u_Q$ is, up to $Cs_1^{-1/2}$ times the density of the defects near $Q$, a mean of the numbers $n_K/(\rho_*\abs K)$ with weights, and $(\cdot)_+$ is convex. This gives the claim.

\emph{The two states.} $\Phi_e$ and $\Phi_f$ are states of the lowest energy for the charge zero and for the charge density $(1-\frac b2)\rho_*+o(1)$. For them $\mathsf a_n$ and $\mathsf o$ are at most $\frac{b}{100}$ by the second and the third claim, for large $s_1$ and small $\zeta$. So the left inequality in \eqref{r:eq:qbounds} gives $\mathsf a_f\le\frac b2$ for $\Phi_e$, and the right one gives $1-\frac b2\le(1+b)\mathsf a_f+\frac b3(1-\mathsf a_f)+\frac b{50}+o(1)$, so $\mathsf a_f\ge1-2b$, for $\Phi_f$.
\end{proof}

\section{Two restricted free energies}\label{r:sec:two}
\subsection{The definition}
Let $\mathsf g_f=1-\mathsf a_f$ and $\mathsf g_e=1-\mathsf a_e$. These are linear functions of the state, the parts of the volume with cubes that are \emph{not} full, and \emph{not} low. For $i=f,e$ let
\begin{equation}\label{r:eq:restricted}
 \cF_i^\mu(f)=\cF^\mu(f)+\kappa''V\,\big(\mathsf g_i(f)-20b\big)_+,\qquad\phi_i(\mu)=V^{-1}\min_f\cF_i^\mu(f) .
\end{equation}
\emph{A state that is mainly full pays nothing for a small part of cubes that are not full, for example for the many small contours that exist at a positive temperature.} We have $\phi_i(\mu)\ge-\mathsf P_L(\mu)$.
\begin{lemma}[The point of coexistence]\label{r:lem:muc}
For large $L$ there is $\mu_L$ with $\abs{\mu_L-\kappa_d}\le\eta_1$ and $\phi_f(\mu_L)=\phi_e(\mu_L)$. We call this number $\phi$. It satisfies $-C\eta_1\le\phi\le o(1)$ as $L\to\infty$.
\end{lemma}
\begin{proof}
For a fixed state $\cF_i^\mu$ is an affine function of $\mu$. So $\phi_f$ and $\phi_e$ are concave and finite, and therefore continuous. We have $S(f)\le C_RV$, and $\mathsf t\,C_R\le\zeta$.

\emph{At $\mu=\kappa-\eta_1$} we have $\cE^\mu_\Lambda=\cE^\kappa_\Lambda+\eta_1q_\Lambda$. So $\phi_e\le V^{-1}\cF^\mu(\Phi_e)\le\zeta$. We claim $\phi_f\ge c\,\eta_1$. Let $f$ be a state. If $\mathsf g_f\le21b$ and $\mathsf a_n\le b$, then $\langle q_\Lambda\rangle\ge\frac12\rho_*V$ by \eqref{r:eq:qbounds}, and the first claim of Lemma~\ref{r:lem:zero} gives $V^{-1}\cF^\mu(f)\ge\frac12\eta_1\rho_*-2\zeta$. In all cases $\eta_1\langle q_\Lambda\rangle\ge-\eta_1\rho_*(b+\mathsf a_n)V$. If $\mathsf a_n>b$, then the second claim of the lemma gives at least $\frac{c_b}{2s_1}b-3a_1-C\eta_1-2\zeta$, and if $\mathsf a_n\le b$ and $\mathsf g_f>21b$, the penalty gives at least $b\kappa''-C\eta_1-2\zeta$. Both are larger than $\eta_1$, because $\eta_1$ is chosen after $s_1$.

\emph{At $\mu=\kappa+\eta_1$} we have $\phi_f\le V^{-1}\cF^\mu(\Phi_f)\le\zeta-\frac34\eta_1\rho_*$. We claim $\phi_e\ge-\frac14\eta_1\rho_*$. By \eqref{r:eq:qbounds} $\langle q_\Lambda\rangle\le\rho_*V(2\mathsf g_e+b+2\mathsf a_n+\mathsf o)$, since $\mathsf a_f\le\mathsf g_e$. Let $\theta=C_b\eta_1$. We add the second claim of Lemma~\ref{r:lem:zero} with the weight $\theta s_1$, the third one with the weight $\theta$ and the first one with the rest of the weights. For a suitable $C_b$ this gives
\[
 V^{-1}\cE^\kappa_\Lambda(f)\ge\eta_1\rho_*(2\mathsf a_n+\mathsf o)-C_b\eta_1\big(s_1a_1+s_1^{-1/2}\big)-\zeta .
\]
The second term is at most $\frac1{100}\eta_1\rho_*$ for large $s_1$. So if $\mathsf g_e\le21b$ and $b$ is small, the claim follows. If $\mathsf g_e>21b$, the penalty is at least $b\kappa''V$, which is larger than $C\eta_1V$. So $\phi_e<\phi_f$ at the first point and $\phi_f<\phi_e$ at the second one, and there is $\mu_L$. We have $\phi\le V^{-1}\cF^{\mu_L}(\Phi_e)\le o(1)$, because the energy of $\Phi_e$ is $o(1)V$ by the definition of $a_0$ in \cite[(3.2)]{M}. The lower bound follows from the displayed inequality in the same way, since $\mathsf g_e\le1$.
\end{proof}

\subsection{The aim}
\begin{proposition}\label{r:prop:main}
There is a sequence of sides $L\to\infty$ for which $-\mathsf P_L(\mu_L)\ge\phi-o(1)$.
\end{proposition}
\begin{proof}[Proof of Theorem~\ref{r:thm:main} from Proposition~\ref{r:prop:main}]
Let $\Phi_{f}^L$ and $\Phi_e^L$ be minimizers of $\cF_f^{\mu_L}$ and $\cF_e^{\mu_L}$, and $\rho_f^L$, $\rho_e^L$ their densities of the charge. By Proposition~\ref{r:prop:main} $\cF^{\mu_L}(\Phi_i^L)\le\phi V\le(-\mathsf P_L(\mu_L)+o(1))V$, and the penalty is $o(1)V$. For all $\mu$
\begin{equation}\label{r:eq:tangent}
 \mathsf P_L(\mu)\ge-V^{-1}\cF^\mu(\Phi_i^L)=-V^{-1}\cF^{\mu_L}(\Phi_i^L)+(\mu-\mu_L)\rho_i^L\ge\mathsf P_L(\mu_L)+(\mu-\mu_L)\rho_i^L-o(1) .
\end{equation}
Here and in the following $L$ belongs to this sequence. For a subsequence $\mu_L\to\mu_{\rm c}$ and $\rho_i^L\to\rho_i$, and \eqref{r:eq:tangent} shows that $\rho_f$ and $\rho_e$ are slopes of supporting lines of $\mathsf P$ at $\mu_{\rm c}$. So $\mathsf f$ is affine between $\rho_e$ and $\rho_f$, with the slope $\mu_{\rm c}$. We have $\mathsf g_f(\Phi_f^L)\le20b+o(1)$ and $\mathsf g_e(\Phi_e^L)\le20b+o(1)$, and by Lemma~\ref{r:lem:profile} below $\mathsf a_n$ and $\mathsf o$ are at most $b$ for both states. So \eqref{r:eq:qbounds} gives $\rho_f\ge(1-25b)\rho_*$ and $\rho_e\le50b\rho_*$. With $b=\nu/100$ this is the theorem.
\end{proof}

\subsection{Linear functionals, and the profile of their minimizers}\label{r:sec:linear}
The joining of two states depends on random choices. So we need functionals that are linear, up to the entropy.
\begin{lemma}[Linear penalty]\label{r:lem:minimax}
There are numbers $\sigma_f,\sigma_e\in[0,1]$ such that for $i=f,e$ and all states $f$
\[
 \cF^{\mu_L}(f)+\sigma_i\kappa''V\big(\mathsf g_i(f)-20b\big)\ge\phi V ,
\]
with equality for $f=\Phi_i^L$.
\end{lemma}
\begin{proof}
The states form a compact convex set. The function $\cF^{\mu_L}(f)+\sigma\kappa''V(\mathsf g_i(f)-20b)$ is convex and continuous in $f$ and affine in $\sigma\in[0,1]$, and its maximum over $\sigma$ is $\cF_i^{\mu_L}(f)$. By the minimax theorem there is $\sigma_i$ for which its minimum over $f$ is $\min\cF^{\mu_L}_i=\phi V$. At $\Phi_i^L$ it is at most $\cF_i^{\mu_L}(\Phi_i^L)=\phi V$.
\end{proof}
We also need two functionals at the temperature zero. Let $\mu_f=\kappa+\kappa''/\rho_*$ and $\mu_e=\kappa-\kappa''/\rho_*$, and
\begin{equation}\label{r:eq:slopes}
 \cG_i(f)=\cE_\Lambda^{\mu_i}(f)-\tfrac12\kappa''V\,\mathsf g_i(f)\qquad(i=f,e) .
\end{equation}
\emph{Here cubes of the wrong kind are rewarded, but the chemical potential makes the mainly full states, or the mainly low states, optimal nevertheless.}
\begin{lemma}\label{r:lem:slopes}
For all states $\cG_f\ge\kappa''\big(\frac12\mathsf g_f-1-2b\big)V$ and $\cG_e\ge\kappa''\big((\frac12-2b)\mathsf a_f-b\big)V$.
\end{lemma}
\begin{proof}
We have $\cE_\Lambda^{\mu_f}=\cE_\Lambda^\kappa-\kappa''q_\Lambda/\rho_*$ and $\cE_\Lambda^{\mu_e}=\cE_\Lambda^\kappa+\kappa''q_\Lambda/\rho_*$. By \eqref{r:eq:qbounds}, $\mathsf a_e\le\mathsf g_f$ and $\mathsf g_e\le\mathsf a_f+\mathsf a_n$
\[
 \tfrac12\mathsf g_f+\frac{\langle q_\Lambda\rangle}{\rho_*V}\le(1+b)-\tfrac12\mathsf g_f+\mathsf a_n+\mathsf o,\qquad\tfrac12\mathsf g_e-\frac{\langle q_\Lambda\rangle}{\rho_*V}\le\tfrac b3-\big(\tfrac12-2b\big)\mathsf a_f+2\mathsf a_n .
\]
It is enough to show $\kappa''(2\mathsf a_n+\mathsf o)\le V^{-1}\cE^\kappa_\Lambda+\frac b2\kappa''$. By Lemma~\ref{r:lem:zero}, with $\kappa''=s_1^{-2}$ and for large $s_1$, $4\kappa''\mathsf a_n\le\frac{c_b}{s_1}\mathsf a_n\le V^{-1}\cE_\Lambda^\kappa+3a_1+\zeta$ and $2\kappa''\mathsf o\le V^{-1}\cE_\Lambda^\kappa+\zeta+C_b\kappa''s_1^{-1/2}$. We take the mean of both, and $3a_1+2\zeta+C_b\kappa''s_1^{-1/2}\le\frac b2\kappa''$.
\end{proof}
Let $\Phi_f^0$ and $\Phi_e^0$ be states for which $\cG_f$ and $\cG_e$ are minimal, and $-\gamma_fV$, $-\gamma_eV$ the minimal values. So
\begin{equation}\label{r:eq:gammas}
 \gamma_f\le(1+2b)\kappa'',\qquad\gamma_e\le b\,\kappa'' .
\end{equation}
\begin{lemma}[Profile]\label{r:lem:profile}
For the four states $\Phi=\Phi_f^L,\Phi_e^L,\Phi_f^0,\Phi_e^0$ we have $\cE^\kappa_\Lambda(\Phi)\le C\kappa''V$, $\mathsf a_n\le b$ and $\mathsf o\le b$, and $\mathsf g_f\le25b$ for the first and the third one, and $\mathsf g_e\le25b$ for the second and the fourth one.
\end{lemma}
\begin{proof}
For $\Phi_i^L$ we have $\cF_i^{\mu_L}(\Phi_i^L)=\phi V\le o(1)V$, and $\cF^{\mu_L}(f)\ge\frac12\cE_\Lambda^\kappa(f)-C\eta_1V$ for all states $f$, as in the proof of Lemma~\ref{r:lem:muc}. So the energy and the penalty are at most $C\eta_1V$, which is small compared with $b\kappa''V$. For $\Phi_f^0$ the value of $\cG_f$ is at most $\cG_f(\Phi_f)\le(\zeta-(1-b)\kappa'')V$, and Lemma~\ref{r:lem:slopes} gives $\mathsf g_f\le8b$. For $\Phi_e^0$ we have $\cG_e(\Phi_e)\le\zeta V$, and Lemma~\ref{r:lem:slopes} gives $\mathsf a_f\le3b$ for small $b$. In both cases $\cG_i\le\zeta V$ and \eqref{r:eq:qbounds} give $\cE_\Lambda^\kappa\le C\kappa''(1+\mathsf a_n+\mathsf o)V+\zeta V$, and the last two terms are estimated as in the proof of Lemma~\ref{r:lem:slopes}. So $\cE_\Lambda^\kappa\le C\kappa''V$, and Lemma~\ref{r:lem:zero} gives $\mathsf a_n\le C_bs_1\kappa''\le b$ and $\mathsf o\le C_bs_1^{-1/2}\le b$. Finally $\mathsf g_e\le\mathsf a_f+\mathsf a_n\le4b$ for $\Phi_e^0$.
\end{proof}
\begin{lemma}[Few doublons]\label{r:lem:few}
Let $0\le\mu\le C$, $\sigma\in[-\frac12,1]$, $i\in\{f,e\}$, $\mathsf t'\in\{0,\mathsf t\}$ and $\cK(f)=\cE_\Lambda^\mu(f)-\mathsf t'S(f)+\sigma\kappa''V\,\mathsf g_i(f)$, with the smallest value $\cK_{\min}$. For all numbers $0\le\vk_x\le\frac U4$ and all states $f$
\[
 \cK(f)-R^2\sum_x\vk_x\langle\sD_x\rangle_f\ge\cK_{\min}-R^2\varepsilon^2J^4\sum_x\vk_x .
\]
\end{lemma}
\begin{proof}
For $\mathsf t'=0$ and $\sigma=0$ this is \cite[Lemma 3.1]{M}. Let $\Psi$ be a state for which the left side is minimal. It minimizes $\langle G\rangle-T'S$, $T'=R^{-2}\mathsf t'$, for the Hamiltonian
\[
 G=\sH+2dq_\Lambda-\mu R^{-2}q_\Lambda-\sum_x\vk_x\sD_x+\sigma\kappa''R^{-d-2}\sum_y\big(1-\mathsf w_i(u_{Q+y})\big) .
\]
So $\Psi$ is the Gibbs state of $G$ with the temperature $T$, or for $\mathsf t'=0$ a mixture of ground states. For the operator $F=c_{x\downarrow}\sD_x$ in the proof of \cite[Lemma 3.1]{M} we have $F^*F=\sD_x$, $FF^*\le1$, and the energy-entropy inequality \cite{ArakiSewell}, which follows on a finite torus from the log-sum inequality in the eigenbasis of $G$,
\begin{equation}\label{r:eq:eeb}
 \langle F^*[G,F]\rangle_\Psi\ge T'\,\langle F^*F\rangle\log\frac{\langle F^*F\rangle}{\langle FF^*\rangle}\ge-T'\,\mathsf d_x\log\frac1{\mathsf d_x},\qquad\mathsf d_x=\langle\sD_x\rangle_\Psi .
\end{equation}
Let $x$ be a site with the largest $\mathsf d_x$. The left side is estimated as there, with a vector in the tensor product of the Fock space and an auxiliary space that represents $\Psi$, and $\mathsf z_x=\sqrt{\mathsf d_x}$. The last sum in $G$ is a function of the configuration. $F$ changes only the at most $C(s_1R)^d$ terms with $x\in\supp\chi_{Q+y}$, each by at most $1$. So this sum contributes at most $C_{s_1}R^{-2}\mathsf d_x$. Together $\frac U2\mathsf d_x\le\varepsilon J\sqrt{\mathsf d_x}+T'\,\mathsf d_x\log\frac1{\mathsf d_x}$ for large $R$. If the last term is at most $\frac U4\mathsf d_x$, then $\mathsf d_x\le16\varepsilon^2J^2U^{-2}=\varepsilon^2J^4$. Otherwise $\mathsf d_x\le e^{-U/4T}$, and this is at most $\varepsilon^2J^4$ too, because $T$ is chosen after $R$ and $\varepsilon\ge R^{-10}$. So the smallest value of the left side of the claim is at least $\cK(\Psi)-R^2\sum\vk_x\mathsf d_x\ge\cK_{\min}-R^2\varepsilon^2J^4\sum_x\vk_x$.
\end{proof}

\section{A region of any shape}\label{r:sec:region}
Let $O$ be a union of cubes $Q$ of the grid with $n_O$ cubes near its boundary, and let $I$ and $A$ be the random sets of \cite[Sections 7 and 6]{M}, $I$ for the joining in the dense region and $A$ for the one in the low region. $\E$ is the mean over all random choices there. All numbers are chosen in the order of Section~\ref{r:sec:setting}, and $L\ge L_0$. For a state $f$ let
\[
 \cF^{\mu,\vk}_Y(f)=\cE_Y^{\mu,\vk}(f)-\mathsf t\,S(f_Y),\qquad\mathsf G_i(Y)=R^{-d}\sum_{x:\,\supp\chi_{Q+x}\subset Y}\langle1-\mathsf w_i(u_{Q+x})\rangle_f .
\]
So $\mathsf G_i(Y)$ is the volume of the wrong cubes in $Y$, and $0\le\mathsf G_i(Y)\le\abs Y$.
\begin{proposition}[Dense region]\label{r:prop:dense}
For all $O$, all states $f$ and all numbers $0\le\vk_x\le\frac U4$
\begin{align*}
 \E\,\cF_I^{\mu_L,\vk}(f)+\sigma_f\kappa''\,\E\big(\mathsf G_f(I)-20b\abs I\big)&\ge\phi\,\E\abs I-\mathfrak p_f,\\
 \E\,\cE_I^{\mu_f,\vk}(f)-\tfrac12\kappa''\,\E\,\mathsf G_f(I)&\ge-\gamma_f\,\E\abs I-\mathfrak p_f .
\end{align*}
Here $\mathfrak p_f$ is the price in \cite[Proposition 7.1]{M},
\begin{multline*}
 \mathfrak p_f=R^2\varepsilon^2J^4\,\E\sum_{x\in I}\vk_x+CR^2\,\E\langle D_{\partial I}\rangle_f+\Big(\frac{C}w+Cb\Big)s_1^{d-1}n_O\\
 +\frac{C}{s_1}\sum_{Q\in\cQ_O}V_\emptyset(Q)+\frac{C_w}{s_1}\sum_{Q\in\cQ_O}\min\big(\gamma(Q),s_1^d\big) .
\end{multline*}
\end{proposition}
\emph{Apart from the displayed term with the numbers $\vk_x$ there is no error that is proportional to the volume of $I$ or of the torus. All other errors are sums over the cubes near the surface, and nothing is assumed about the form of $I$. (If the surface is so large that $n_O$ is of the order of the volume, the price is so too.)}
\begin{proof}
Let $\cK$ be the functional in Lemma~\ref{r:lem:minimax} for $i=f$, with $\Phi=\Phi_f^L$ and $\mu=\mu_L$, for the first claim, and $\cK=\cG_f$, $\Phi=\Phi_f^0$ and $\mu=\mu_f$ for the second one. So $\cK_{\min}=\cK(\Phi)$ is $\phi V$ or $-\gamma_fV$. As in the proof of \cite[Proposition 7.1]{M} we join $f$ in $I$ with a translate $\Phi_z$ of $\Phi$ in $I'$, where $z$ is a uniformly distributed translation of the torus that is independent of everything else. Let $\omega$ stand for all random choices of the geometry, for $z$ and for the other parameters of the construction, and $\Xi_\omega$ for the new state. \emph{The labels that are measured in the construction, and the recorded places of the doublons, do not belong to $\omega$. They are summed inside of the density matrix $\Xi_\omega$, as in \cite[Section 13]{J}.} We replace it by its mean over the gauge transformations $e^{i\alpha q_\Lambda}$, so that it commutes with the charge. This changes neither the energies, nor the numbers of the wrong cubes, nor the restriction to $I\cup I'$ in Step 2, which is a product of two states that commute with the charge.

\emph{Step 1, the energy.} The proof there estimates the energy of $\Xi_\omega$ from above, for an arbitrary state $f$ and for every state $\Phi$ with $\cE^\kappa_\Lambda(\Phi)\le V$. It is not needed that $\Phi$ is nearly a ground state. With $\vk_x^\omega=\vk_x\one(x\in I)$
\[
 \E\,\cE^{\mu,\vk^\omega}_\Lambda(\Xi_\omega)\le\E\,\cE_I^{\mu,\vk}(f)+\frac{\E\abs{I'}}V\,\cE^\mu_\Lambda(\Phi)+\mathfrak p_f',
\]
where $\mathfrak p_f'$ is $\mathfrak p_f$ without its first term, which comes from Lemma~\ref{r:lem:few} in Step 4. This holds for $\mu=\mu_L$ and for $\mu=\kappa$, since $\abs{\mu_L-\kappa}\le\eta_1$ is small compared with all other constants except $R^{-1}$ and $\varepsilon$. For $\mu=\mu_f$ we use it for $\kappa$ and add the term $-\kappa''q/\rho_*$. There are no doublons in the layer between $I$ and $I'$, so the charge of the layer is not negative, and its term has the good sign. Only the removal of defects in $I$ near the hot cubes can lower the charge in $I$. But the estimate for it, \cite[(7.1)]{M}, see \cite[Lemma 14.1]{J}, holds for every bounded chemical potential, and we use it for $\mu_f$. The price of $\Phi$ contains the numbers $\nu_\emptyset(\Phi^\circ)$ and $\nu_*(\Phi^\circ)$. By Lemma~\ref{r:lem:profile} the energy per volume of $\Phi$ is at most $Cs_1^{-2}$. So the estimate in the proof of \cite[Proposition 7.3]{K}, for $d=3$ of \cite[Proposition 5.1]{J}, gives $\nu_*(\Phi^\circ)\le C_{w,\eta}(\delta+s_1^{-2})$, up to terms that are small if $\varepsilon$ is small and $R$ is large. We choose $s_1$ large, then $\delta$ small, and then $\varepsilon$ small and $R$ large, such that $C_w\nu_*(\Phi^\circ)\le\frac1w$, and such that the contribution of $\nu_*(\Phi^\circ)$ to $\nu_\emptyset(\Phi^\circ)$ is at most $Cb$. The charge density of $\Phi$ is at least $(1-30b)\rho_*$ by \eqref{r:eq:qbounds}. So $\nu_\emptyset(\Phi^\circ)\le Cb$ as in \cite[Section 8.2]{M}.

\emph{Step 2, the entropy.} Let $\cL$ be the layer between $I$ and $I'$. We claim that the restriction of $\Xi_\omega$ to $I\cup I'$ is the product of the restrictions of $f$ to $I$ and of $\Phi_z$ to $I'$, up to the removal of defects of $f$ near hot cubes. More precisely, if $\mathcal R_\omega$ is the operation that removes them,
\[
 (\Xi_\omega)_{I\cup I'}=\mathcal R_\omega(f_I)\otimes(\Phi_z)_{I'} .
\]
In fact, the construction starts from independent copies of the two states. For fixed labels its operations preserve the trace and act only on what lies outside of $I$ in the first copy and outside of $I'$ in the second one: the isometry $\mathcal V$ of \cite[Section 13]{J} and \cite[Section 6]{K} is the identity on the holes and spins in $I$ and in $I'$, and maps everything else into the layer and an auxiliary space, which is traced out. The labels of $f$ and of $\Phi_z$, on which $\mathcal V$ depends, are independent, and they are read outside of $I$ and outside of $I'$. So their sum gives back the two restrictions. The doublons are measured outside of $I$ and $I'$ only. Which cubes are hot depends only on mean values. Near them the defects in $I$ at a distance of less than $4$ from the surface are removed, completely or with an amplitude, see (5) in the proof of \cite[Proposition 7.1]{M}, and this is an operation on these sites. There are at most $C_Rn_O$ sites in $\cL$ and in $I$ at a distance of at most $4$ from the surface. By \eqref{r:eq:ssa}, Lemma~\ref{r:lem:local} and then Lemma~\ref{r:lem:shearer} for the mean over $z$
\[
 \begin{aligned}
 \E\,S(\Xi_\omega)&\ge\E\,S\big((\Xi_\omega)_{I\cup I'}\big)-C_Rn_O\\
 &\ge\E\,S(f_I)+\E\,S\big((\Phi_z)_{I'}\big)-C_Rn_O\ge\E\,S(f_I)+\frac{\E\abs{I'}}V\,S(\Phi)-C_Rn_O .
 \end{aligned}
\]
\emph{This is the only place where the form of the region could have been important.} The error $\mathsf t\,C_Rn_O$ is contained in the price, since $T$ is chosen last.

\emph{Step 3, the wrong cubes.} $\mathsf g_f$ is a linear function of the state. There are translates $Q+x$ whose supports are not contained in $I$ or in $I'$, or meet the set where defects have been removed. In our units they have at most the volume $Cs_1^dn_O$. So
\[
 V\,\E\,\mathsf g_f(\Xi_\omega)=\E\,\mathsf G_f(I)+\E\abs{I'}\,\mathsf g_f(\Phi)+\mathcal O(s_1^dn_O) .
\]
With the factor $\kappa''=s_1^{-2}$ this error costs $Cs_1^{d-2}n_O$, which is contained in the price.

\emph{Step 4, the end.} We use Lemma~\ref{r:lem:few} for every $\omega$, with the state $\Xi_\omega$ and the numbers $\vk_x^\omega$, and take the mean. With the three steps, and since the left side of the claim is what $f$ contributes in $I$,
\[
 \cK_{\min}\le\big[\text{left side of the claim}\big]+\frac{\E\abs{I'}}V\,\cK_{\min}+\mathfrak p_f .
\]
(For the constant $-20b\,\sigma_f\kappa''V$ we use $V=\abs I+\abs{I'}+\abs\cL$.) The layer has the volume $\abs\cL\le Cws_1^{d-1}n_O$. Since $\abs{\cK_{\min}}\le C\kappa''V$, all terms with $\abs\cL$ are contained in the price.
\end{proof}
\begin{proposition}[Low region]\label{r:prop:low}
For all $O$, all states $f$ and all numbers $0\le\vk_x\le\frac U4$
\begin{align*}
 \E\,\cF_A^{\mu_L,\vk}(f)+\sigma_e\kappa''\,\E\big(\mathsf G_e(A)-20b\abs A\big)&\ge\phi\,\E\abs A-\mathfrak p_e,\\
 \E\,\cE_A^{\mu_e,\vk}(f)-\tfrac12\kappa''\,\E\,\mathsf G_e(A)&\ge-\gamma_e\,\E\abs A-\mathfrak p_e,
\end{align*}
\[
 \mathfrak p_e=R^2\varepsilon^2J^4\,\E\sum_{x\in A}\vk_x+\frac C{s_1}\sum_{Q\in\cQ_O}\langle h_Q+D_Q\rangle_f+Cb\,s_1^{d-1}n_O .
\]
\end{proposition}
\begin{proof}
We use the proof of \cite[Proposition 6.1]{M} in the same way, with $\Phi_e^L$ and $\Phi_e^0$. Here the new state is the product of the restrictions of two states, from which the defects near the surface have been removed, and there is no layer. The removal is an operation on the sites at a distance of at most $3$ from the surface. The density of the charge of $\Phi$ is at most $Cb$ by Lemma~\ref{r:lem:profile} and \eqref{r:eq:qbounds}, and it has at most $CR^{-2}U^{-1}$ doublons per volume by \cite[(3.3)]{M}. So the density of its holes is at most $Cb$ too. The wrong cubes near the surface cost $Cs_1^{d-2}n_O$, which is contained in $Cb\,s_1^{d-1}n_O$ because $s_1$ is large depending on $b$. The loss of entropy costs $\mathsf t\,C_Rn_O$, which is contained in it too, because $T$ is chosen last. The other steps are the same.
\end{proof}
\begin{corollary}\label{r:cor:region}
Let $\mathfrak q\ge0$ be a number that may depend on the realization of $I$ or $A$.

(a) Let $f$ be a state with $\langle q_I\rangle_f\ge(1-2b)\rho_*\abs I-\mathfrak q$ and $\langle q_I\rangle_f\le3\rho_*\abs I+\mathfrak q$ for all realizations of $I$. Then $\E\,\cF_I^{\mu_L,\vk}(f)\ge\phi\,\E\abs I-\mathfrak p_f-C\kappa''\,\E\,\mathfrak q$.

(b) Let $f$ be a state with $\abs{\langle q_A\rangle_f}\le b\rho_*\abs A+\mathfrak q$ for all realizations of $A$. Then $\E\,\cF_A^{\mu_L,\vk}(f)\ge\phi\,\E\abs A-\mathfrak p_e-C\kappa''\,\E\,\mathfrak q$.
\end{corollary}
\emph{So the penalty can be dropped. A region with too many wrong cubes, which has nevertheless the right charge, has a positive energy per volume.}
\begin{proof}
(a) If $\E\,\mathsf G_f(I)\le20b\,\E\abs I$, this is the first claim of Proposition~\ref{r:prop:dense}. Otherwise the second one gives with $\cE_I^{\kappa,\vk}=\cE_I^{\mu_f,\vk}+\kappa''q_I/\rho_*$ and \eqref{r:eq:gammas}
\[
 \E\,\cE_I^{\kappa,\vk}(f)\ge\kappa''\big(10b+(1-2b)-(1+2b)\big)\E\abs I-\mathfrak p_f-C\kappa''\,\E\,\mathfrak q=6b\,\kappa''\,\E\abs I-\mathfrak p_f-C\kappa''\,\E\,\mathfrak q .
\]
The change from $\kappa$ to $\mu_L$ costs at most $\eta_1(3\rho_*\abs I+\mathfrak q)$, and $\mathsf tS(f_I)\le\mathsf t\,C_R\abs I$. Both are small compared with $b\kappa''\abs I+\kappa''\mathfrak q$, and $\phi\le o(1)$.

(b) In the same way the second case gives $\E\,\cE_A^{\kappa,\vk}(f)\ge\kappa''(10b-b-b)\,\E\abs A-\mathfrak p_e-C\kappa''\,\E\,\mathfrak q$.
\end{proof}

\section{The free energy of a leaf}\label{r:sec:leaf}
\begin{proposition}\label{r:prop:leaf}
For every leaf $\lambda$ of \cite[Section 4]{M}, every number $k$ of levels, all $0\le\vk_x\le1$ and every state $f$ on the support of the leaf
\[
 \cF_\Lambda^{\mu_L,\vk}(f)\ge\phi V+\tfrac12c_*b^{(d-1)/d}s_1^{d-1}\langle\Pay\rangle_f-R^2\varepsilon^2J^4\sum_x\vk_x-o(1)V\qquad(L\to\infty).
\]
For a fixed $k$ the $o(1)$ is uniform in the leaves, in $f$, in $\vk$ and in the chemical potential $\mu_L$ with $\abs{\mu_L-\kappa}\le\eta_1$, because the excess of the one-body energies, which is used in \cite[Section 8]{M}, is defined in \cite[Section 4]{J} with a number $\kappa_R$ that does not depend on $\mu_L$.
\end{proposition}
\begin{proof}
We go through the proof of \cite[Proposition 8.1]{M} with the chemical potential $\mu_L$ in place of $m$. All estimates near the contour hold as there, because they need only that $\abs{\mu_L-\kappa}\le\eta_1$ is small depending on $\delta$ and the numbers before it, as fixed in Section~\ref{r:sec:setting}.

\emph{The three regions.} The sets $I$, $A$ and $Y$ are the same, also the numbers $\vk'_x=\vk_x+\frac U8\one(x\in\cN)\le\frac U4$, and the energy is the sum \cite[(8.5)]{M} for each realization. By subadditivity $S(f)\le S(f_I)+S(f_A)+S(f_Y)$. All cubes of $Y$ belong to the set $\cN$ near the contour, so by \cite[(8.1)]{M} $\mathsf tS(f_Y)\le\mathsf t\,C_R\abs\cN\le\mathsf t\,C_R'\langle\Pay\rangle$, which is as small as we like.

\emph{The two bounds.} The bounds \cite[(8.6) and (8.8)]{M} for the two regions are replaced by Corollary~\ref{r:cor:region} with the numbers $\vk'_x$, (a) for the state $\hat f$ there and (b) for $f$. The states $\hat f$ and $f$ have the same restriction to $I$, so $\cF_I^{\mu_L,\vk'}$ is the same for both.

\emph{The charges.} In \cite[(8.7)]{M} it is shown that $\langle q_A\rangle_f\le\frac b3\rho_*v(\sL)+\mathfrak q$. Here $q_A$ is the sum of the $N_Q$ over the cubes $Q\subset\cO^-$ in the interior and of a sum over the sites in the cubes of $\partial\cO^e$. The cubes in $\cO^-$ form whole deep blocks with the label $e$, and cubes that have been read and have the label $e$. So the labels give both $\pm\sum_{Q\subset\cO^-}N_Q\le\frac b3\rho_*\abs{\cO^-}$, and the other sites contribute at most the number of the defects in the cubes of $\partial\cO^e$. For $I$ the same decomposition holds with $\partial\cO_r^f$, and the labels $f$ restrict the charge of a deep block and of a cube to $[1-2b,2+2b]$ times $\rho_*$ times the volume. By \cite[(8.3)]{M} for the defects near the surfaces
\[
 \mathfrak q\le Cs_1^d\big(\#\partial\cO_r^f+\#\partial\cO^e\big)+C\langle D_\cN\rangle_f .
\]
So $C\kappa''\mathfrak q\le Cs_1^{d-2}(\#\partial\cO_r^f+\#\partial\cO^e)+\epsilon_R\DD$. This has the form of the price in \cite[(8.12)]{M}, which contains the factor $\frac1{s_1}s_1^{d-1}$. \emph{Nothing is known about the small cubes in the deep blocks, but for Corollary~\ref{r:cor:region} the charge of the region is enough.}

\emph{The sum.} The volume terms are $\phi(\abs I+\abs A)=\phi V-\phi\abs Y\ge\phi V-o(1)V$ by Lemma~\ref{r:lem:muc}. All prices are those of \cite[(8.12)]{M} up to constants that depend only on $d$, together with the price $Cs_1^{d-2}(\#\partial\cO_r^f+\#\partial\cO^e)$ of the charges and the entropy of $Y$. After the mean over $r$ the price of the charges is at most $C(b^{(d-1)/d}s_1)^{-1}$ times the gain $b^{(d-1)/d}s_1^{d-1}\langle\Pay\rangle$ of the contour, which is small, because $s_1$ is chosen after $b$. The entropy of $Y$ is small compared with the gain, because $T$ is chosen last. So these terms are absorbed, and the rest of the proof there gives the claim, with at least half of the gain. The term $\frac12(m-m')\rho_lv(\sL)$ does not occur.
\end{proof}

\section{The number of the leaves}\label{r:sec:count}
We consider only leaves with a support that is not empty, since the other ones have $\theta_\lambda=0$. For a leaf let $\mathsf n(\lambda)$ be the smallest value of $\Pay$ on its support. ($\Pay$ depends on the configuration through the numbers $\abs{u_Q}$ of the cubes of $\sM$.) So a lower bound for $\Pay$ that holds for all configurations in the support is one for $\mathsf n(\lambda)$.
\begin{proposition}\label{r:prop:count}
There is a number $C_{s_1}$, which depends on $d$, $b$ and $s_1$, such that for all $\beta\ge C_{s_1}$ and all $k$
\[
 \log\sum_\lambda e^{-\beta\,\mathsf n(\lambda)}\le\log2+\delta_k(\beta)\,V,\qquad\delta_k(\beta)\to0\quad(k\to\infty).
\]
\end{proposition}
\begin{proof}
Let $\mathfrak B_j$ be the set of the blocks of level $j$ that have been read and that have the label $n$ or a neighbor of level $j$ that has been read and has another label. We call them \emph{bad}, and $n_j$ is their number.

\emph{Step 1, bad blocks are expensive.} We claim
\begin{equation}\label{r:eq:bad}
 \mathsf n(\lambda)\ge c\,\gamma_j\Big(\frac{\ell_j}{s_1}\Big)^{d-1}n_j\qquad(1\le j\le k).
\end{equation}
For the blocks with the label $n$ this is \cite[Lemma 4.1(a)]{M}, for every configuration in the support, and so also for all bad blocks that are neighbors of them, since a block has at most $3^d-1$ neighbors. It remains to consider neighbors with the labels $f$ and $e$. Let $B$, $B'$ be neighbors of level $j$ with the labels $f$ and $e$. For $j\ge2$ they are not deep, so their children have been read by the rule (R2) of \cite[Section 4.2]{M}. There is a cube $W$ that consists of $2^d$ blocks of level $j$ and contains both. Let $\phi_n$ and $\mathsf m$ be the part of the volume of $\sM$ in $B\cup B'$ and $(s_1/\ell_j)^d$ times the sum of $\abs{u_Q}$ over the cubes of $\sM$ in $B\cup B'$. If $\phi_n+\mathsf m\ge c_1$ with a small absolute constant $c_1$, then $\Pay_{B\cup B'}\ge c(\ell_j/s_1)^d$. Otherwise $1-2b\le u_B$ shows as in the proof of \cite[Lemma 4.1(a)]{M} that $\sF$ has at least a fifth of the volume of $B$, and $u_{B'}\le\frac b3$ shows that the complement of $\sF$ has at least half of the volume of $B'$. The relative isoperimetric inequality in $W$ gives at least $c(\ell_j/s_1)^{d-1}$ pairs of neighbors $Q\in\sF$, $Q'\notin\sF$ in $W$, and each of them is a pair of the contour or contains a cube of $\sM$. Every block of level $j$ belongs to at most $C$ cubes $W$. This proves \eqref{r:eq:bad}.

\emph{Step 2, what determines a leaf.} The order of the reading is deterministic: which block is read next, and when the reading stops, is a function of the labels that have been found before. The children of a block are read together, in a fixed order. For $j<k$ let the \emph{string} of level $j$ be the list of the blocks of level $j$ that are read, \emph{in the order of the reading}, where only the following is noted for each of them: ``not bad'', or its label if it is bad. We claim: \emph{the leaf is determined by $\mathfrak B_k$ with the labels of its blocks and by the strings of the levels $j<k$, if $\mathfrak B_k\ne\emptyset$. If $\mathfrak B_k=\emptyset$, there are two leaves.}

In fact, a block that is not bad has the label $f$ or $e$, and all its neighbors of the same level that have been read have the same label. At the level $k$ all blocks are read, and they form a connected set. If $\mathfrak B_k=\emptyset$, all have the same label, all are deep, there is no contour, and nothing more is read. Otherwise there is a path of neighbors from any block to $\mathfrak B_k$, and the block has the label of the first bad block on this path. So all labels of level $k$ are known. Now assume that all labels up to some moment are known. Then we know the block $B'$ whose children are read next, and its level $j+1$. The next $(\ell_{j+1}/\ell_j)^d$ entries of the string of level $j$ belong to the children of $B'$, which form a connected set. If one of them is bad, the labels of all of them follow as before. If none of them is bad, they all have the label $f$, or all the label $e$. Since $u_{B'}$ is the mean of the numbers $u$ of the children, and since $b_j<b'_{j+1}$ and $e_j<e'_{j+1}$, $B'$ has the same label in this case. So the labels of the children are known too. \emph{It is not necessary to know in advance the blocks whose children are read by the rule (R3), although this depends on the contour.}

\emph{Step 3, the count.} Let $n\ge1$. We count the leaves with $n\le\mathsf n(\lambda)<n+1$ and with a given nonempty set $\mathfrak B_k$ with given labels. By \cite[Lemma 4.1(b)]{M} the children of at most $C\,\mathsf n(\lambda)$ blocks of level $j+1$ are read. So the string of level $j$ has at most the length $N_j=C(\ell_{j+1}/\ell_j)^dn$, and by \eqref{r:eq:bad} it has at most $C_jn$ bad entries, with $C_j=C\gamma_j^{-1}(s_1/\ell_j)^{d-1}$. There are at most $5$ labels. We write ``not bad'' for the missing entries. This does not identify two leaves, because the reconstruction in Step 2 finds also the moment when the reading stops, and does not use the rest of the strings. So we get at most
\[
 \sum_{m\le C_jn}5^m\binom{N_j}m
\]
strings. This number is $1$ if $C_jn<1$. Otherwise it is at most $\exp\big(C\,C_jn\log(C\ell_{j+1}^d/\min(C_j,1))\big)$. Since $\ell_{j+1}\le\ell_j^{100}$ and $C_j^{-1}\le\ell_j^{d-1}$, the logarithm is at most $C\log\ell_j$ for large $s_1$. The sum of $C_j\log\ell_j$ over $j$ is finite, because $\ell_j\ge s_1^{10^{j-1}}$ and $\gamma_j=2^{-j-2}b$. So there are at most $e^{C'n}$ such leaves, where $C'$ depends on $d$, $b$ and $s_1$, \emph{and not on $k$ and $V$.}

If $\mathfrak B_k\ne\emptyset$, there is a contour, and $\mathsf n(\lambda)\ge1$. Let $\beta\ge8C'+8$. We use \eqref{r:eq:bad} for $j=k$ with a half of $\beta$, and for the rest $\sum_{n\ge1}e^{C'n-\beta n/2}\le1$. With $x_k=5\exp(-\frac\beta2c\,\gamma_k(\ell_k/s_1)^{d-1})$ we get
\[
 \sum_\lambda e^{-\beta\,\mathsf n(\lambda)}\le2+\sum_{n_k\ge1}\binom{V/\ell_k^d}{n_k}x_k^{n_k}\le1+\exp\Big(\frac{x_kV}{\ell_k^d}\Big)\le2\exp\Big(\frac{x_kV}{\ell_k^d}\Big) .
\]
So the claim holds with $\delta_k(\beta)=x_k\ell_k^{-d}$.
\end{proof}

\section{Proof of Proposition \ref{r:prop:main}}\label{r:sec:end}
Let $f$ be a state for which $\cF^{\mu_L}$ is minimal. We use \cite[Proposition 5.3]{M} with $c_4=\frac1{16}c_*b^{(d-1)/d}$, for the chemical potential $\mu_L$. Let $p_\lambda=\Tr\theta_\lambda f\theta_\lambda$ and $f_\lambda=p_\lambda^{-1}\theta_\lambda f\theta_\lambda$.

\emph{The entropy of the labels.} The map $\psi\mapsto\sum_\lambda\theta_\lambda\psi\otimes\ket\lambda$ is an isometry, because $\sum\theta_\lambda^2=1$. So the image of $f$ has the entropy $S(f)$. If we measure $\lambda$, the entropy does not decrease, and so
\begin{equation}\label{r:eq:labels}
 S(f)\le\sum_\lambda p_\lambda S(f_\lambda)-\sum_\lambda p_\lambda\log p_\lambda .
\end{equation}
With Proposition~\ref{r:prop:leaf} for every leaf and \cite[(5.6)]{M}, and with $K=\frac14c_*b^{(d-1)/d}s_1^{d-1}$,
\[
 -\mathsf P_L(\mu_L)V=\cF^{\mu_L}(f)\ge\phi V+\sum_\lambda p_\lambda\big(K\,\mathsf n(\lambda)+\mathsf t\log p_\lambda\big)-\big(2a_k+o(1)\big)V .
\]
The variational principle for finitely many numbers says that
\[
 \sum_\lambda p_\lambda\big(K\,\mathsf n(\lambda)+\mathsf t\log p_\lambda\big)\ge-\mathsf t\log\sum_\lambda e^{-K\mathsf n(\lambda)/\mathsf t} .
\]
For small $T$ we have $K/\mathsf t\ge C_{s_1}$, and Proposition~\ref{r:prop:count} gives
\[
 -\mathsf P_L(\mu_L)\ge\phi-\mathsf t\,\delta_k(K/\mathsf t)-2a_k-o(1)\qquad(L\to\infty),
\]
where $o(1)$ contains the term $\mathsf tV^{-1}\log2$. Here $L$ runs through the multiples of $\ell_kR$ and of the other numbers that are needed for this $k$, and $a_k+\delta_k\to0$ as $k\to\infty$. So for a sequence of $k\to\infty$ and sides $L_k$ that grow fast enough we get the claim. \emph{$T$ does not depend on $k$, because none of the conditions on $T$ contains $k$.}\qed

\section*{Acknowledgments}
This work was done overwhelmingly by AI models, under author's supervision and steer, variously using Anthropic's Claude, OpenAI's ChatGPT and Google's Gemini. The author assumes full responsibility for the correctness of this manuscript.

\end{document}